\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.85in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,url}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Complete classes for causal e-process and test supermartingale mergers:
progressive freezing, neutral padding and projective online testing},pdfauthor={Jing Qian}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathcal F}
\newcommand{\FDP}{\operatorname{FDP}}
\newcommand{\ec}{\mathsf E}
\newcommand{\scs}{\mathsf S}
\newcommand{\mc}{\mathsf M}
\newcommand{\TGD}{\textsc{TGD}}
\newcommand{\DHeide}{\textnormal{\textsc{DH}}}
\newcommand{\pf}{\textup{PF}}
\newcommand{\sfw}{\textup{SF}}
\newcommand{\one}{\mathbf 1}
\newcommand{\calR}{\mathcal R}
\newcommand{\calI}{\mathcal I}
\newcommand{\td}{\mathrm d}
\title{\LARGE Complete classes for causal e-process and\\
test supermartingale mergers\\[5pt]
\large Progressive freezing, neutral padding and projective online testing}
\author{Jing Qian\thanks{\raggedright ORCID: \texttt{0009-0009-2961-3648}. Code, certificates, logs and Lean~4 proofs: \url{https://github.com/Civitasmass/common-filtration-simes} (tag \texttt{v1.0}).}\\ \normalsize Independent Researcher}
\date{December 29, 2026}

\begin{document}
\maketitle
\begin{abstract}
A causal merger combines parallel evidence processes using their full
observed histories. We characterize the rules that preserve validity at
all stopping times in a common filtration. For e-process inputs, one
Borel strategy must dominate every report by progressively freezing
shares of the inputs. For test supermartingales the strategy may
rebalance a long-only portfolio. We characterize the maximal rules in
both classes. Increasing reports have the same validity test in the two
models, yet even one input and two updates can preclude an increasing
freezing strategy. Neutral padding on a countably infinite universe
forces symmetric admissible e-process mergers to be constant. For test
supermartingales a symmetric rule can invest after the first departure
from one. We apply it to dynamic e-closure with a shared control.
We also give a finite linear program for the sharp expected maximum
false discovery proportion of the Benjamini--Hochberg procedure.
With two true nulls and one false null the risk has five linear pieces
and initial slope $41/36$, a multiplier of $41/24$ relative to the
level times the true-null fraction.
\end{abstract}

\section{Introduction}

An experiment reports the values $1,1/2,1$ at three successive dates.
Every stopped value is at most one. A trader who holds
cash until the dip and then buys two shares finishes with two.
The original path is a valid e-process. For a test supermartingale,
the conditional mean bound requires losses on other continuations
of the same past to offset such a recovery. This elementary difference
determines which operations on evidence are universally valid.

The question arises in dynamic e-closure. At each date one would like
to combine the evidence against the hypotheses in any finite
intersection, using the past of every stream in that intersection.
For a rule that uses just the current vector, de Heide \cite{dh},
hereafter \DHeide, Theorem~4.2, reduces the problem to merging arbitrarily
dependent e-values \cite{vw,wang}. The admissible rules are weighted
averages with a possible constant term. Remark~4.3 and Section~4.5 of
\DHeide\ leave the characterization of mergers that use the full
paths for future work. The inputs here
evolve in parallel. A sequence of conditionally valid one-step
e-values, as in \citet{vwseq}, provides different information.

We answer this question by testing a merger on finite trees on which
the date of reporting is itself observed. At a continuing node the
value of the option to wait before stopping an input can exceed its
current value. In the dual problem each such excess forbids a purchase
of that input. What remains is \emph{progressive freezing}. Starting
from fixed shares, the rule can convert any part of each remaining
position into cash at the observed price. The choice can depend on
all streams. One strategy covers all dates, even on the infinite
discrete clock. A maximal strategy uses the full budget and retains
every available share at a zero price. A test supermartingale has
zero excess. This releases exactly the restriction on purchases.

Tavyrikov, Goeman and de Heide \cite{tgd}, hereafter \TGD,
Lemma~4.4 and Section~F.5, show how adapted stopping budgets can
exploit a common filtration. Theorems~\ref{thm:pf} and \ref{thm:sf}
give converses for causal reports. They concern a single Borel rule
working under every law. For one Borel event of paths on a finite
horizon, \citet[Theorem~2]{he} (version~2) proved that the worst-case
probability is the least cost of adapted stopping weights, capped at
one, with a Borel cover. Applied to an indicator paid at the last date
under the mean start, Theorem~\ref{thm:pf} is this duality, and both
arguments pass from finite linear programs to a measurable cover.
The rules considered here are arbitrary nonnegative reports that may be
claimed at any stopping time. A single strategy must then cover all
dates, also on the infinite clock, and we identify the maximal and
the extreme strategies. For test supermartingale inputs
Theorem~\ref{thm:sf} is a superhedging duality for long-only
portfolios, in the tradition of the pathwise inequalities of
\citet{bn}. What it adds is the treatment of the two output types
and the description of the admissible rules. A martingale majorant of an e-process under
a given law \cite{rrlk} can depend on the law. We use this distinction
in Theorem~\ref{thm:inc}. For reports increasing in all observations,
one can transfer validity between the input classes, but imposing
the same order on the dominating strategy can require extra capital.

The information available to the stopper also matters.
Appendix~\ref{app:seed} gives separate tests for averaged reports
and reports selected by a publicly observed independent seed.

A further restriction comes from future hypotheses. Adding streams
that have always been one should preserve the evidence already
available. Theorem~\ref{thm:pad} extends the rigidity in \DHeide,
Theorem~4.8 and Corollary~4.13, to causal e-process mergers.
For test supermartingales one may instead wait for a departure from
one. In Section~\ref{sec:online} we use this rule to construct
symmetric projective intersection tests. The resulting guarantees
concern a whole family of candidate sets, in the spirit of simultaneous
inference by closed testing \cite{gs,ghs}. Admissibility of the merger
itself refers to the evidence reported at every reachable history.

We also study the loss obtained by taking the maximum false discovery
proportion \emph{before} expectation. For a fixed family, \TGD,
Sections~7.3--7.4, give bounds for self-consistent reports from running
$p$-values. In Section~\ref{sec:risk} we price this loss exactly by
recording threshold crossings. The finite stopping duality for
common-filtration $p$-values of \citet{he} (version~2) and the Simes
calculations in \citet{qian} concern crossing events. Here the payoff
varies with the attainable proportions of true nulls among
the rejections. \TGD, Section~9, leave open the exact correction for the
expected maximum and the best bound at a fixed level. For every
number of hypotheses, number of true nulls and level,
Theorem~\ref{thm:risk} gives the sharp value for the
Benjamini--Hochberg procedure as a finite linear program.
The criterion, called SupFDR, was introduced for online testing by
\citet{xr}. It differs from the false discovery rate of a procedure
applied to running maxima, studied by \citet{carefree}, where the
maximum over time is taken inside each coordinate. The distinction already changes the sharp multiplier
when only one of three hypotheses is false.

\subsection{Experiments and conventions}\label{sec:model}

Time is $0,\ldots,T$ with $T\ge1$, or $\N_0$. There are $K\ge1$
inputs, with $K$ finite. We work under one law at a time on arbitrary
filtered probability spaces. Every process is nonnegative, finite
valued and adapted to the same filtration $(\F_t)$, which can contain
information beyond the observations. For a composite null the
requirements hold under each law in it. We use the following types.
\begin{itemize}
\item $\ec$ denotes an e-process. For every common stopping time
$\tau$ it satisfies
$\E[X_\tau\ind_{\{\tau<\infty\}}]\le1$, with zero payment at infinity.
\item $\scs$ denotes a supermartingale and $\mc$ a martingale, each
with the stated initial bound. With the almost sure cap these are a
test supermartingale (TSM) and a test martingale, respectively.
\end{itemize}
Bounded stopping times suffice, by Fatou's lemma applied to
$\tau\wedge n$. This also reconciles the stopping conventions in
\TGD, (2.1) and Definition~2.1, and \DHeide, Definition~2.3. Optional
sampling at bounded times follows by summing increments on
$\{\tau>t\}\in\F_t$. In particular both martingale types belong to
$\ec$ under the following three start conventions, each imposed
coordinatewise.
\[
\begin{array}{lll}
 \text{mean start}&\E X_0^i\le1&\text{random initial values allowed},\\
 \text{cap start}&X_0^i\le1\ \text{a.s.}&\text{the TSM convention},\\
 \text{unit start}&X_0^i=1\ \text{a.s.}&\text{fixed prices}.
\end{array}
\]
The mean start for $\scs,\mc$ extends the test
convention. An arrow specifies the input and output types. An $\ec$
output always uses the stopping bound, including its initial mean
bound. Unless further qualified an $\scs$ output has the mean bound.
We give the separate initial test for a TSM output and for
normalization to one. The online application uses unit starts.

Write $h=(x_0,\ldots,x_t)$, $x=x(h)=x_t$, $hy=(x_0,\ldots,x_t,y)$
and $h^-$ for deletion of the last observation. A causal rule
$F(h)=F_t(h)$ is a nonnegative finite Borel function of these data at
each date. A valid rule gives the stipulated output for every allowed
experiment. A class is complete if every valid rule is dominated by a
member of the class, itself valid. We order reports pointwise at all
dates of the specified horizon on all \emph{reachable} histories,
those having positive probability in some allowed experiment.
Admissibility means maximality in this order, with the comparison class
specified when restricted.

For $\ec$ all histories obeying the start convention are reachable.
For $\scs,\mc$ one must also impose
\begin{equation}\label{eq:reach}
 x_s^i=0\quad\Longrightarrow\quad x_{s+1}^i=0
 \qquad(0\le s<t,\ 1\le i\le K).
\end{equation}
Indeed, a nonnegative supermartingale is absorbed at zero almost
surely. Conversely at $x$ give the prescribed child $y$ probability
$p\in(0,1)$ so small that $py\le x$, and use $(x-py)/(1-p)$ on the
other branch, holding that branch fixed. Iterate along the path.
A mean root can be produced in the same way from an artificial parent
at $\one$. A cap or unit root can be deterministic. For $\ec$, place
a small mass on the desired path, with zeros elsewhere, sharing a
required unit root and revealing the branch only at date one in that
case. Choose the mass times the largest prescribed value at most one.
The bound follows even if the branch is visible at a free root.

The reachable sets are Borel. On a literal larger domain containing
an impossible history a finite unrestricted report can always be raised
there. Thus literal maximality would fail. For example, at a unit start
one can report one everywhere except for $1+y^2$ at $(1,0,y)$,
$y>0$. Every TSM law sees only ones as reports. No finite holding at
$(1,0)$ can cover these formal children. We specify separately when
monotonicity compares even such histories.

\section{Stopping on finite trees}\label{sec:tree}

\subsection{Reporting and the value of waiting}

Fix a finite prefix-closed forest, with roots $R$, child sets $C(h)$
and possibly different branch lengths. Let $p_h$ be the unconditional
mass reporting at $h$, and $m_h=\sum_{g\succeq h}p_g$ the mass arriving
there, including $p_h$. The filtration reveals the current price and
whether the report occurs now. On the continuing part the input stopper
can still take the current price before learning the child. If $s_{hi}$
is the mass-weighted optimal stopped value in the subtree just before
the reporting flag, then
\[
 s_{hi}=p_h x_i+\max\left\{(m_h-p_h)x_i,\,
                         \sum_{g\in C(h)}s_{gi}\right\}.
\]
Here and below $x_i=x_i(h)$ at the parent. The excess
$r_{hi}=s_{hi}-m_hx_i$ is nonnegative and vanishes at leaves.
Allowing upper bounds on these excesses gives the stopped experiment
for $\ec$ in \eqref{eq:primal}.
\begin{equation}\label{eq:primal}
\begin{aligned}
 \text{maximize}\quad &\sum_h p_h F(h)\\
 \text{subject to}\quad &\sum_h p_h\le1,\\
 &\sum_{h\in R}\big(m_h x_i(h)+r_{hi}\big)\le1
                                      &&(i\le K),\\
 &\sum_{g\in C(h)}\big[m_g(x_i(g)-x_i(h))+r_{gi}\big]\le r_{hi}
                                      &&(h\text{ internal},\ i\le K),\\
 &p_h,r_{hi}\ge0 .
\end{aligned}
\end{equation}
Leaf excesses are fixed at zero. Backward induction gives the least
feasible excesses for fixed masses. For $\scs$ delete all excesses.
The internal rows compare conditional means on continuing atoms.
For $\mc$ make these internal rows equalities, keeping the root bound.

These tests retain exactly the information needed for the stopped
objective. In a richer filtration any policy on the pruned tree lifts
to a stopping time cut off at reporting. The conditional mean rows
also survive aggregation over each continuing atom. Conversely, take
atoms indexed by reported histories with masses $p_h$ and reveal only
prices and flags. After a report keep prices constant, so the recursion
above is exact. On a bounded grid one can also continue a martingale
by mixing grid endpoints with the required means.

We explain the subprobability convention because disclosure at time
zero can change validity. At mean or cap start add missing mass at a
zero root. At a unit root for $\scs,\mc$ add it to reports at the
root. For $\ec$ with a future date add it to the \emph{continuing}
side of the unit root, with future prices zero, concealing this branch
until date one. The new cost in coordinate $i$ is
$\max\{1,p_{\rm root}+\sum_g s_{gi}\}=1$ by the old bound. For a
root-only experiment put the missing mass there. Completions can use
an enlarged tree within the allowed domain and cannot lower a
nonnegative objective. On the full grids below they stay on the grid.

\subsection{Dual strategies}

Let $c,b_i,q_i(h)$ price respectively the mass row, the initial rows
and the internal rows. Set $q(\varnothing)=b$ at the artificial
parent of all roots. In the column of $p_h$ the initial value and the
increments from strict ancestors sum to the wealth $W(h)$ defined by
\begin{equation}\label{eq:gains}
 W(x_0)=c+b\cdot x_0,\qquad
 W(hy)=W(h)+q(h)\cdot(y-x).
\end{equation}
The dual minimizes $c+\sum_i b_i$ with $c,b\ge0$ and $W(h)\ge F(h)$
at each node. Each internal excess column for $\ec$ has coefficient
$q_i(h^-)-q_i(h)$. Together with the signs of the row prices this
gives
\begin{equation}\label{eq:ceil}
                 0\le q(h)\le q(h^-).
\end{equation}
For $\scs$ only the lower bound remains. Include the simultaneous
zero child at each internal node to obtain $q(h)\cdot x\le W(h)$.
For $\mc$ the internal multipliers on a finite grid may be signed.
In all cases the zero primal is feasible and constant cash covers
a finite table, so finite linear programming duality gives attainment
and equality of values.

Put $\omega_i(h)=q_i(h^-)-q_i(h)$. For $\ec$ the gains telescope to
\begin{equation}\label{eq:freeze}
 W_t=c+\sum_{i=1}^K\left[
  \sum_{s<t}\omega_i(x_{0:s})x_s^i+
  \left(b_i-\sum_{s<t}\omega_i(x_{0:s})\right)x_t^i\right].
\end{equation}
We call \eqref{eq:gains}--\eqref{eq:freeze} progressive freezing
(\pf). Each sale fixes the value of some shares permanently.
The initial cost is at most one unless a different price is specified.
We call a strategy saturated if this cost is one.

On a finite grid the largest increasing table below a given wealth at
each date is $\min_{g\ge h}W(g)$. In particular all increasing valid
tables are increasing minorants of these minima for the corresponding
dual. There is also a direct convex description for $\ec$. Fill any
unused cost with cash and divide the initial capital into a cash
interval and coordinate intervals of lengths $b_i$. A level
$u\in(0,b_i]$ stays invested while $u\le q_i(h)$ and freezes on first
failure. Integration gives \eqref{eq:freeze}. Thus a saturated wealth
is a mixture of cash and single-coordinate stopping tables. For a
minorant $F$, independently keep each entry of each sampled table with
probability $F(h)/W(h)$, taking zero when $W(h)=0$, and replace it by
zero otherwise. The resulting mean is $F$. This proves that the valid
polytope is the convex hull of these masked pure tables. Intersecting
it with the order constraints can create new vertices.

\subsection{From finite tests to Borel controls}\label{sec:selection}

The following selection argument is necessary because minimizing a
feasible holding separately at each history can destroy measurability.
The restrictions in the lemma can involve several decisions made on
one path.

\begin{lemma}[Finite witnesses]\label{lem:select}
Suppose the histories at each of countably many dates are standard
Borel, with Borel prefix maps and extension relations. Each decision
takes values in a fixed compact metric space for that date, possibly
with a common initial decision. At a prefix impose countably many weak
inequalities, Borel in the observations and continuous in the decisions
along that prefix for fixed observations. If every finite subsystem is
feasible, there is one Borel strategy satisfying all the inequalities.
\end{lemma}

\begin{proof}
First ignore measurability. The restrictions define closed sets in
the product of the compact decision spaces over all nodes. The finite
intersection property gives an assignment. Fix a viable common initial
decision, if present. Given the previously chosen Borel decisions,
call a current value viable if the entire remaining subtree can be
filled with that value. At a fixed history the viable values form a
compact set by projection of a closed subset of a compact product.

For a fixed nonempty compact cell $C$ of current values, let $B_C$
consist of histories with no viable choice in $C$. This is an analytic
set. Indeed a failure has a finite witness, by the same compactness
with the cell constraint added. Code a witness by finitely many
descendant histories, test indices and an identification pattern for
their common prefixes. The consistency of such a pattern is Borel.
For fixed lengths and pattern the finite decision product $P$, with
current factor $C$, is fixed. If the proposed restrictions are
$g_j(w,a)\le0$ with data $w$, their inconsistency means
\[
 \min_{a\in P}\max_j (g_j(w,a))_+>0 .
\]
The minimum equals the infimum over a fixed countable dense subset of
$P$. It is Borel in $w$ by continuity in $a$. Projection over the
witness data and a countable union prove analyticity.

We recall the needed form of Lusin separation. Disjoint analytic sets
have a Borel separator. To see this, embed the base as a Borel subset
of a Polish space and represent the sets as projections of closed
sets with witnesses in Baire space $\N_0^{\N}$. For this representation
one starts with closed sets and open sets (countable unions of closed
sets). A first integer codes countable unions and a tuple of witnesses
codes countable intersections. Induction for a Borel set and its
complement gives the assertion for Borel relations. An additional
standard Borel variable can be coded as a Borel subset of Baire space
and included in the witness. If the projections were inseparable,
splitting either into countably many pieces would leave one piece
inseparable from the other projection, by union or intersection of
separators. Successively restrict both closed sets by one more witness
digit and by countable closed covers of the base with diameters tending
to zero in a complete metric, keeping an inseparable pair. The
closures of the two projected pieces meet at every stage. The nested
restrictions therefore yield a common base limit and two convergent
witnesses. Closedness puts the limit in both projections, a
contradiction. Restrict the separator back to the base. For finitely
many analytic sets with empty intersection, enlarge each in turn to
a Borel set disjoint from the intersection of the others, using the
previous enlargements. The Borel supersets still have empty intersection.

Cover the current decision space by finitely many compact cells of
diameter at most $1/2$, then each by finitely many compact subcells
of diameter at most $1/4$, and so on. On the Borel region where the
parent cell has been chosen, the bad sets of its children have empty
intersection. Use the preceding enlargement and choose the first child
whose enlarged bad set misses the history. The limit of fixed
representatives of the chosen cells is Borel and viable, by compactness
of the viable set. Its viability ensures that every immediate successor
admits a continuation. Distinct successor subtrees share only the
decisions already fixed. Induction over dates now satisfies every
finite-prefix test.
\end{proof}

For \pf\ the decision spaces are the initial simplex and $[0,1]^K$.
For long-only self-financing wealth we use fractions $a_i\ge0$ with
$\sum_i a_i\le1$, setting $a_i=0$ at $x_i=0$. At positive prices
$q_i=a_i W(h)/x_i$. These formulas are continuous in the decisions
at fixed observations, including zero wealth. All affordable positions
on live coordinates are represented.

\paragraph{Why a least weight can fail.}
There is a Borel set $C\subset[1,2]\times[0,1/2]$ with non-Borel first
projection. Here is a construction. In Baire space code pairs of
equal-length finite strings by an enumeration. A sequence $z$ specifies
membership by positive entries in that enumeration. Requiring every
paired prefix of $(x,y)$ to be marked in $z$ defines a closed relation
in $(z,x,y)$, universal for closed sets of pairs by marking the prefixes
that meet the desired set. Let $U_z$ be the projection of the section
onto $x$. Every Borel set occurs as a $U_z$ by the representation in
the proof. Hence $D=\{z:z\in U_z\}$ is analytic and non-Borel, since
$D^c=U_a$ would give $a\in D$ exactly when $a\notin D$. Encode Baire
space in each interval of positive length by concatenating blocks of
$n$ ones and a zero for successive digits $n$, using Cantor digits
$2,0$ and rescaling. The image (infinitely many separators) and decoder
are Borel. Apply this to a closed relation projecting to $D$.

Now start at one with one full share and no prior freeze. Pay zero
before date two and $x\ind_C(x,y)$ there, where $x,y$ are the two
updates. Freezing everything at date one is a Borel cover. But the
least $w\in[0,1]$ satisfying $wx+(1-w)y\ge x\ind_C(x,y)$ for every
$y$ equals the indicator of the projection of $C$, since $y<x$ on
$C$. Even the conditional supremum of the payoff is non-Borel.
Selection of a feasible strategy avoids this obstruction.

\section{Complete classes for causal mergers}\label{sec:classes}

\subsection{E-process inputs}

\begin{theorem}[Progressive freezing]\label{thm:pf}
At a mean, cap or unit start, the following are equivalent for a causal
rule $F$.
\begin{enumerate}
\item The rule is valid for $\ec\to\ec$.
\item Every finite test \eqref{eq:primal} has value at most one.
\item One Borel \pf\ wealth of cost at most one dominates $F$ at all
dates and histories with the stipulated start.
\end{enumerate}
Every valid rule has an admissible majorant. The admissible rules are
exactly the wealths satisfying
\begin{equation}\label{eq:repair}
 c+\sum_i b_i=1,\qquad
 q_i(h)=q_i(h^-)\quad\text{if }x_i(h)=0
\end{equation}
at every decision date. The extreme maximal rules are cash and one
full share of a single input until a Borel stopping decision, possibly
never, subject to \eqref{eq:repair}.
\end{theorem}

\begin{proof}
The reported experiment gives the second assertion from the first.
Given the second, duality supplies feasible decisions on every finite
forest, with one initial choice across all its roots. Close any finite
list of restrictions under prefixes and apply Lemma~\ref{lem:select}.
This gives the third assertion at all dates at once.

For the converse we record the stopping-budget argument of \TGD,
Lemma~4.4. If $d_s\ge0$ is adapted and $\sum_s d_s\le b$ pathwise for
a deterministic $b$, put $\sigma_u=\inf\{s:\sum_{v\le s}d_v\ge u\}$
for $0<u\le b$, with $\inf\varnothing=\infty$. These are stopping
times. By the lengths of the successive intervals and Tonelli,
\begin{equation}\label{eq:tonelli}
 \E\sum_s d_s X_s
 =\int_0^b \E[X_{\sigma_u}\ind_{\{\sigma_u<\infty\}}]\,\td u
 \le b .
\end{equation}
For a bounded reporting time $\tau$, spend the freezes $\omega_i$ at
$s<\tau$ and the whole remaining position at $s=\tau$. Both decisions
are adapted. Formula~\eqref{eq:tonelli} bounds the contribution of
coordinate $i$ to \eqref{eq:freeze} by $b_i$. Add cash and use Fatou
for general $\tau$. In particular a terminal-only claim is covered by
the same theorem on setting the earlier reports to zero. For a
nonnegative terminal claim the terminal expectation test already
implies every stopped test of this extension.

Add unused initial cost to cash. At each zero price retain the
\emph{repaired} incoming holding, returning to the original outgoing
holding whenever the price is positive. The new positions remain
nonincreasing and dominate the old positions. Extra holdings at a zero
cost nothing and add their amounts times the next prices to the gain.
Discarding an available share there would therefore allow a strict
improvement at a child with a positive rebound. This proves existence
of a dominating wealth satisfying \eqref{eq:repair}.

Suppose another saturated wealth $W'$ dominates such a $W$. At a mean
start use the zero vector and unbounded coordinate axes to get
$c'\ge c$ and $b'\ge b$. Equal costs force equality. At a cap start,
testing the root with just coordinate $i$ zero and all others one gives
$b'_i\le b_i$. At that root $q_i=b_i$ by \eqref{eq:repair}. Sending
the next price of $i$ to infinity forces $b'_i\ge q'_i\ge b_i$,
even in the presence of initial slack at that root. This uses $T\ge1$.
At a unit start the root wealths already agree. At any prefix with
equal wealth, domination on the children says
\[
            (q'(h)-q(h))\cdot(y-x)\ge0\qquad(y\ge0).
\]
Unbounded axes imply $q'\ge q$ and the zero child forces equality on
positive prices. At zeros the incoming ceilings agree by induction
and \eqref{eq:repair} forces equality there too. This proves equality
throughout. Any valid improvement could itself be majorized by a
saturated wealth, proving maximality.

At a unit root use the canonical representation $b=q(\one)$,
$c=1-\sum_i b_i$, so that no redundant freeze occurs at time zero.
Split the saturated budget into levels as in Section~\ref{sec:tree}.
Each level satisfies the zero-price restriction. A split initial
budget is detected by varying the first free vector, and a strictly
intermediate single-input holding is detected by varying a child.
In either case some evaluation of the level policies is nonconstant
on sets of positive length. Splitting at that evaluation yields two
distinct barycentres satisfying \eqref{eq:repair}. They are Borel by
integration. Conversely in any convex decomposition of a maximal rule
into valid rules, majorize each component by a saturated repaired wealth.
Their average cannot have increased anywhere by maximality, so each
component was already such a wealth. Affine evaluations identify the
initial coefficients (the outgoing ones at a unit root) and all
subsequent holdings. An initial vertex and binary holdings admit only
the trivial decomposition. This proves extremality also in the entire
convex class of valid rules.
\end{proof}

\paragraph{Consequences for initial and current reports.}
At a unit start $W_1=1+b\cdot(x_1-\one)$ in the canonical convention.
At a mean start $W_0=1+b\cdot(x_0-\one)$ for a saturated strategy.
Requiring $F_0=1$ at every mean root forces the dominating strategy
to have $c=1$ by evaluation at zero, and hence $F\le1$. If the same
map $f$ of current observations is used at every date, evaluate the
majorant at the unit prefix and all its children. This gives
\[
 f(y)\le 1+w\cdot(y-\one),\qquad w\ge0,\quad \sum_i w_i\le1.
\]
The right side works at every date by holding fixed shares. It is
maximal even among causal rules. This recovers \DHeide, Theorem~4.2, for
increasing pointwise mergers. The necessity of the majorant did not
use monotonicity.

\subsection{Test supermartingale and martingale inputs}

A long-only self-financing strategy with cash (\sfw) uses
\eqref{eq:gains} with initial cost at most one and
\begin{equation}\label{eq:sf}
 q_i(h)\ge0,\qquad q(h)\cdot x\le W(h),\qquad
 q_i(h)=0\ \text{when }x_i=0 .
\end{equation}
The last convention is immaterial on \eqref{eq:reach}. In this
subsection prices after the root have no upper bound. At a mean start
the initial test for a report is domination by $c+b\cdot x_0$ with
$c,b\ge0$, $c+\sum_i b_i\le1$. At a cap or unit start use $W_0=1$
at each allowed root and require $F_0\le1$ there.

\begin{theorem}[Self-financing portfolios]\label{thm:sf}
On reachable paths $\scs\to\ec$ and $\mc\to\ec$ have the same valid
rules, the Borel minorants of Borel \sfw\ wealth. For $\scs$ or $\mc$
inputs with $\scs$ output the exact test is the initial test above
and, at each nonterminal reachable $h$, existence of $v(h)$ satisfying
\eqref{eq:sf} at wealth $F(h)$ such that
\begin{equation}\label{eq:local}
 F(hy)\le F(h)+v(h)\cdot(y-x)
 \quad\text{for every reachable child }hy .
\end{equation}
These holdings may be chosen Borel. In all four classes the admissible
rules are the saturated \sfw\ wealths. For a TSM output impose
$F_0\le1$ at each possible root even on mean inputs, and for unit
output impose $F_0=1$. In these two output variants the maximal
portfolios start with wealth one at every root.
\end{theorem}

\begin{proof}
For $\scs\to\ec$ use the $\scs$ dual on finite trees of reachable
histories. Include the zero child wherever a decision is made and
set dead holdings to zero. Lemma~\ref{lem:select} with portfolio
fractions gives \eqref{eq:sf} simultaneously. For cap inputs every
permitted root can be tested deterministically, and constant initial
wealth one covers any feasible affine initial allocation there.
Conversely, at the next step the wealth is nonnegative cash
$W(h)-q(h)\cdot x$ plus $q(h)\cdot X_{t+1}$. Conditional integration
of the nonnegative terms gives conditional expectation at most $W(h)$,
with equality for $\mc$. Truncation justifies pulling out even
unbounded measurable holdings. Integrability follows by induction.
Bounded optional sampling and Fatou prove validity of every minorant.

To see why $\mc$ requires the same tests, take a finite $\scs$
experiment through date $n$. At each filtered atom, including the
reporting information, let the old next mean be $m\le x$. Retain the
old kernel with probability $1-\eta$ and otherwise insert the child
\[
                 z=\frac{x-(1-\eta)m}{\eta},\qquad 0<\eta<1.
\]
The new kernel has mean $x$. Keep the choice hidden until the
transition, distinguish coincident children by labels, hold the new
branch constant and report there at the first available date if still
pending. One may do the same at an artificial mean parent. Unit and
cap roots can be left unchanged. The original contribution to the
expected report survives with factor at least $(1-\eta)^{n+1}$.
All other contributions are nonnegative. A strict violation persists
for small $\eta$ without any continuity of $F$. The inserted values
can grow without bound.

For $\scs$ output the initial test follows by the one-date dual and
compactness, or by deterministic root tests under the cap. At any
reachable history insert a finite next kernel of mean at most $x$ on
a positive atom realizing that history. The conditional inequality
must hold there. For $\mc$ use the same replacement just described
and let $\eta$ tend to zero on the retained atoms. On a finite list
of children including zero the dual to maximizing
$\sum_j p_jF(hy_j)$ subject to $\sum_j p_j=1$, $p_j\ge0$ and
$\sum_jp_jy_j\le x$ supplies $d+v\cdot y_j\ge F(hy_j)$ with
$v\ge0$, $d+v\cdot x\le F(h)$. The zero child gives $d\ge0$.
Raise $d$ to $F(h)-v\cdot x$. Fractions of the reported wealth and
Lemma~\ref{lem:select} give \eqref{eq:local} for every child.
Conversely the same conditional calculation proves the supermartingale
inequality. Retaining the slack in cash at each step constructs a
dominating \sfw\ wealth. If an initial cap or equality is imposed on
the output, start this construction with one in cash.

Top up unused initial cost. At mean starts without an extra output
constraint, equality of the initial affine reports under domination
follows as in Theorem~\ref{thm:pf}. In the other cases both saturated
reports start at one. At a prefix of equal wealth vary each live
price over all nonnegative values and use the zero child. All live
holdings must agree, and dead coordinates stay zero. Induction
establishes maximality and the asserted complete classes.
\end{proof}

The extreme maximal portfolios choose a single asset or cash initially
when the initial allocation is free. After each observation with
positive wealth they invest entirely in one live asset or cash.
Indeed a split at a single prefix can be written as an average of two
different allocations. Leave all other fractions unchanged. Subsequent
wealth is linear in the wealth entering each child, giving a
nontrivial decomposition. The same holds for a split initial budget.
Conversely majorize the summands of any decomposition as in
Theorem~\ref{thm:pf}. Child evaluations identify each allocation at
positive wealth, where a vertex cannot split. At zero wealth there is
only the zero continuation.

The distinction between the two outputs persists on constant inputs.
The deterministic reports $(1,1/2,1)$ are below cash but violate
\eqref{eq:local}. The distinction between the inputs persists even
without any zero price. Hold the first input through date one, then
invest its value in a second positive input, keeping cash at a zero
denominator. This saturated portfolio pays two on the deterministic
e-process paths $(1,1,1)$ and $(1,1/2,1)$. The local test for
$\scs$ output in Theorem~\ref{thm:sf} uses $\scs$ or $\mc$ inputs.
For general $\ec$ inputs even tracking one input up to its first zero
and staying at zero thereafter meets the affine child inequalities
but fails the supermartingale requirement on the dip.

\section{Increasing reports and the cost of monotone wealth}
\label{sec:inc}

In this section take mean or unit starts. A report is increasing if
it is nondecreasing in every scalar entry of the entire history at a
given date, throughout the start domain, including formal revivals in
\eqref{eq:reach}. For histories of the same length write $g\gg h$ if
every free scalar entry of $g$ is strictly larger than its counterpart
in $h$. Fixed unit entries stay fixed, so a fixed root compares to
itself. For a \pf\ wealth set
\begin{equation}\label{eq:envelope}
                        U_W(h)=\inf_{g\gg h}W(g).
\end{equation}
Let $D$ be all rational histories in the start domain over all dates.
Write $\mathcal C$ for the increasing nonnegative tables on $D$ satisfying
$\sum_h p_h f(h)\le1$ for every rational finite forest and every
rational feasible $p,r$ in \eqref{eq:primal}. Define
$Af(h)=\inf_{d\in D,\ d\gg h} f(d)$, at the same date.

\begin{theorem}[Increasing complete class]\label{thm:inc}
For increasing Borel rules with $\ec$ output the input tests
$\ec,\scs,\mc$ agree. The $U_W$ form an increasing Borel complete
class and themselves have $\scs$ output on $\scs$ inputs.
An increasing valid rule is maximal among increasing valid rules on
the full start domain precisely when
\begin{equation}\label{eq:rational}
      F=A(F|_D),\qquad F|_D\ \text{is maximal in }\mathcal C .
\end{equation}
Every increasing valid rule has an increasing admissible majorant.
Even for $K=1$, $T=2$, an increasing valid rule can have no
increasing \pf\ majorant of unit cost. A necessary four-row problem then has exact cost $6/5$.
\end{theorem}

\begin{proof}
\emph{Transfer of validity.}
For each input of one $\ec$ experiment through $n$, put $Z_n=X_n$ and
$Z_s=\max\{X_s,\E[Z_{s+1}\mid\F_s]\}$ backwards. By induction the
first equality $Z_s=X_s$ attains the stopping value, so $\E Z_0\le1$.
The process
\[
 N_t=Z_t+\sum_{s<t}\big(Z_s-\E[Z_{s+1}\mid\F_s]\big)
\]
is a nonnegative martingale dominating $X$. At a unit root $Z_0=1$
almost surely. These constructions use the same filtration and can
be extended constantly after $n$. Full-history monotonicity transfers
every bounded test from $\mc$ to $\ec$. The reverse implications are
inclusions of experiments. For a single all-time majorant under the
law one may take the increasing limits of the finite-horizon $Z_s$ at
each fixed $s$. Their means are bounded by one by the stopping
interpretation. Conditional monotone convergence gives a supermartingale
and the same compensator gives the martingale.

\emph{Strict upper histories.}
If $F\le W$ is increasing, then $F(h)\le U_W(h)$. Each strict sublevel
set of $U_W$ is a union of relatively open lower boxes, one for each
$g$ with $W(g)$ below the level. Thus $U_W$ is upper semicontinuous,
increasing and finite. An infimum over a closed upper orthant would
pose a projection problem. Also $U_W$ can exceed $W$ at a discontinuity
of the past. For instance, hold one input and freeze at date one
only if its value is exactly $1/2$. At $(1,1/2,2)$ the wealth is
$1/2$ while the envelope is two. Validity thus needs a separate proof.

Take any finite stopped $\ec$ experiment. Raise every free entry by
$\epsilon>0$. At a mean start the input costs increase by at most
$\epsilon$. Use the perturbed branch with probability
$\rho=1/(1+\epsilon)$ and zeros otherwise. At a unit start keep the
root fixed, duplicate the initial information and reporting decision
on the second branch, and conceal the independent coin until date one.
Thereafter the second branch has zero prices. For any prospective
input stop, the event $A\in\F_0$ of continuing past the root is the
same on both branches. Its old expected payment on $A$ was at most
$\Prob(A)$, by stopping at zero time on $A^c$. Its new contribution
is at most $\rho(1+\epsilon)\Prob(A)$, and the contribution on $A^c$
is $\Prob(A^c)$. Thus the perturbed experiment is valid. The new
wealth on the retained branch dominates the old envelope at reporting,
so $\rho\,\E U_W(X_{0:\tau})\le1$. Let $\epsilon\downarrow0$ and use
the finite tests in Theorem~\ref{thm:pf}.

For the stronger output, fix $g\gg h$. Compare $hy$ with
$g(y+\epsilon\one)$, then use continuity of the affine last step to
obtain $U_W(hy)\le W(gy)$. Under any finite kernel with mean at most
$x(h)$ the expectation of the latter is at most $W(g)$ since
$q(g)\ge0$ and $x(g)\ge x(h)$. Infimizing gives the finite local
tests of Theorem~\ref{thm:sf}. The initial report is $W_0$ by affinity.

\emph{A countable maximality test.}
On a finite rational forest the feasible polytope has rational
vertices. It is bounded since the root constraints bound the root
excesses and the internal rows successively bound their descendants.
Thus rational tests suffice even for real feasible masses.
Every coordinate $f(h)$ in $\mathcal C$ is bounded by
$M(h)=\max(1,\max_{s,i}x_s^i)$, by placing mass $1/M(h)$ on that
path. Hence $\mathcal C$ is closed in a countable product of compact
intervals and compact. It contains $F|_D$ for each increasing valid
$F$.

For $f\in\mathcal C$, the function $Af$ is increasing and upper
semicontinuous, with $(Af)|_D\ge f$. Repeat the perturbation argument,
rounding every free entry to the next strictly higher multiple of
$1/N$, even at grid points, with $\epsilon=1/N$. Rounding respects
shared prefixes. Merging equal rounded prefixes can only remove
information. The new stopped law has rational prices and its bound
follows from $\mathcal C$ for real masses. On the retained branch
the rational report is at least the original $Af$. Taking limits
proves validity. Also $F\le A(F|_D)$ for increasing $F$.
Consequently a maximal rule equals its extension and must restrict
to a maximal table, since an improved table extends to an improved
rule. Conversely a dominating increasing rule with the same rational
table cannot exceed its extension. This proves \eqref{eq:rational}.

Explicitly, for each rational $d$ and each rational $a>f(d)$, replace
$f$ by $\max(f,a)$ on the rational upper orthant of $d$ at that date.
Maximality is equivalent to some finite payoff test failing for each
such replacement. This is the smallest increasing change taking
$f(d)$ to at least $a$, and a strict improvement permits such an $a$.
Finally enumerate $D=(d_j)_{j\ge1}$ and maximize
$\sum_j2^{-j}f(d_j)/M(d_j)$ on the compact subset above $F|_D$.
Uniform convergence gives continuity and positive weights give a
maximal table. Its extension is the desired majorant. Every maximal
increasing rule therefore equals some $U_W$.

\emph{Failure of increasing freezing.}
Report the first input through date one. With $x=X_1^1$ and $y=X_2^1$
report from date two onwards
\begin{equation}\label{eq:hull}
 B(x,y)=
 \begin{cases}
 \min(y,1),& x<1,\\
 x,&x\ge1 .
 \end{cases}
\end{equation}
The rule is increasing, including across $x=1$. Hold the share until
date one. Freeze if $x\ge1$, otherwise mark through date two and
freeze. This wealth dominates $B$ but decreases from two to one
between $(1/2,2)$ and $(1,2)$.

In fact the reports are maximal among increasing rules. Majorize any
increasing improvement by a saturated \pf\ wealth. The initial
reports force full first exposure to input one, by the root comparison
at mean start and the unbounded child test at each root. For $x\ge1$
the payment at $y=0$ forces immediate freezing. For $x<1$ the demand
at $y=1$ forces full holding. For $x<1,y\ge1$ compare with $x=1$ by
monotonicity to bound every later report by one. For $x<1,0<y<1$
wealth at date two is $y$, and if there is another date the required
payment $y$ at next price zero forces freezing. At $y=0$ compare
with arbitrarily small positive $y$ at fixed later observations.
These bounds give equality at every date.

Fix the root and any other inputs at one. Write a proposed increasing
\pf\ majorant's date-one value as $c+bx$, and its next holdings at
$x=1/2,1$ as $u,v$. The date-one demand at $2$, the demands at
$(1,0),(1/2,1)$, and the order comparison at $y=2$ give
\begin{equation}\label{eq:four}
\begin{aligned}
 c+2b&\ge2, & c+b-v&\ge1,\\
 c+b/2+u/2&\ge1, & b/2+v-3u/2&\ge0,
\end{aligned}
\qquad 0\le u,v\le b .
\end{equation}
The multipliers $(1,1,3,1)/5$ in row order give $c+b\ge6/5$.
The feasible point $(c,b,u,v)=(2,4,2,1)/5$ meets all four rows
with equality. This prices precisely the four-row grid restriction,
which already rules out a unit-budget increasing \pf\ majorant.
\end{proof}

The cap-start variant genuinely differs. With one input, report one
initially and the current input thereafter. This increasing reset rule
works for cap-start $\scs$ because one covers $X_0$. For $\ec$ take
$X_0=0$ and $X_1=0$ or $2$ equiprobably, already revealed by $\F_0$,
holding thereafter. Every stopped input is bounded by $X_1$. Reporting
at zero time on the low event and later on the high event pays $3/2$
in expectation. The Snell majorant would start at two on the high
event. Appendix~\ref{app:grid} gives a separate obstruction caused by
a missing intermediate price on a bounded grid.

\section{Neutral padding and the first investment}\label{sec:pad}

Let $\calI$ be a countable label universe. Each nonempty finite
$S\subseteq\calI$ has a rule $F^S$ valid on its full input domain.
Use mean or unit starts and the default output bounds, including
unit-start TSMs when both sides start at one. Write $\iota_{B,S}h$
for the history obtained by adding identically unit paths for labels
in $S\setminus B$. Set $F^\varnothing=1$ for bookkeeping. The
all-subset comparison is
\begin{equation}\label{eq:pad}
 F^B(h)\le F^S(\iota_{B,S}h)
 \quad(\varnothing\ne B\subseteq S,\ h\text{ reachable on }B).
\end{equation}
We call equality projectivity. Symmetry is invariance under all label
permutations within each $S$. For saturated portfolios let the first
exposure be $w_i^S=b_i^S$ at a mean start and $w_i^S=q_i^S(\one)$
at a unit start.

\begin{theorem}[Projective complete classes]\label{thm:pad}
Suppose each rule is individually admissible for $\ec\to\ec$, or
each is individually admissible for one of the four arrows of
Theorem~\ref{thm:sf}. Then \eqref{eq:pad} is equivalent to equality
there, and to the following two conditions on the corresponding
portfolios.
\begin{enumerate}
\item There are unique $w_i\ge0$ with $\sum_{i\in\calI} w_i\le1$
and $w_i^S=w_i$ for every $i\in S$.
\item On each padded decision prefix the outgoing holdings of all
retained labels equal their holdings in the smaller portfolio.
\end{enumerate}
On a countably infinite universe symmetry forces every admissible
$\ec\to\ec$ rule in such a family to equal one. For $\scs$ or $\mc$
inputs symmetry forces zero first exposure and zero holdings in any
label with an entirely unit past. It permits nonconstant admissible
projective families. In either model every family satisfying
\eqref{eq:pad} has an individually admissible projective majorant in
the unrestricted class.
\end{theorem}

\begin{proof}
The padded restriction of a valid rule is valid on the smaller
experiment, by adjoining deterministic unit streams. Maximality on
$B$ turns the inequality into equality. Every saturated wealth is
one on the all-unit history. At the first free observation vary each
retained coordinate, obtaining equality of its coefficients with
those of the singleton. The budget on each finite set gives the sum
bound. Subtract equality at a parent from equality at its children
and vary the retained next prices. For \pf\ all prices are free,
whereas for \sfw\ only live prices vary and dead holdings are zero.
This identifies precisely the stated holdings. Conversely these
conditions propagate equality by \eqref{eq:gains}, since the additional
increments vanish. The reachable domain matters. For example
$1+|S|\ind_{\{\text{a zero has revived}\}}$ agrees with cash on
reachable $\scs$ paths and satisfies the literal one-sided comparison,
but equality can fail on impossible histories.

Symmetry of each pair forces all the $w_i$ equal. On $N$ labels their
common value is at most $1/N$, and on a countably infinite universe
it is zero. Under \eqref{eq:ceil} every later exposure is then zero.
For \sfw, add arbitrarily many neutral copies of a label whose entire
past is one. Wealth stays unchanged. Compatibility and symmetry of
the reports, hence of the identified holdings, give the same position
in each copy. Each share costs one. Affordability forces that position
to vanish.

For the promised example start in cash. At each decision history on
$S$ let
\begin{equation}\label{eq:depart}
\begin{aligned}
 D^S(h)&=\{i\in S:x_t^i>0,\ x_s^i\ne1\text{ for some }s\le t\},\\
 W^S(hy)&=
 \begin{cases}
 W^S(h),&D^S(h)=\varnothing,\\[2pt]
 \displaystyle \frac{W^S(h)}{|D^S(h)|}
       \sum_{i\in D^S(h)}\frac{y_i}{x_t^i},&D^S(h)\ne\varnothing .
 \end{cases}
\end{aligned}
\end{equation}
This \emph{departure rule} invests equal amounts in the indicated
live assets. The holdings cost exactly the available wealth when
$D^S(h)$ is nonempty, and are Borel. Added unit paths never enter
$D^S$, so induction gives projectivity even on the formal price
domain. Theorem~\ref{thm:sf} gives admissibility on reachable paths.
The path $1,1/2,1$ has positive probability on a martingale tree and
pays two. Thus date two is the first possible nontrivial date with
a unit root. At a mean root starting at $1/2$ one step suffices.

For joint majorization, consider histories on all labels with only
finitely many paths deviating from one. At each date this is a
standard Borel space, a countable union of finite-dimensional slices.
Retain \eqref{eq:reach} for \sfw. Use $b_i\in[0,1]$ with every finite
partial sum at most one, and write
\[
                   W_0=1+\sum_i b_i(x_0^i-1).
\]
At a unit start use $b=q(\one)$. Use \eqref{eq:ceil} for \pf\ and
portfolio fractions with every finite partial sum at most one for
\sfw. The products of the decision intervals are compact metrizable.
On a fixed path only finitely many terms in the initial deviations
or in any gain are nonzero. At each history require $W(h)\ge
F^S(h|_S)$ for every finite nonempty $S$ containing the deviating
labels. These countably many path constraints have the regularity of
Lemma~\ref{lem:select}.

A finite subsystem involves only finitely many labels in the tests
and deviations. A saturated majorant on their union, extended by zero
holdings elsewhere, works by \eqref{eq:pad}. Use cash for the empty
union. Lemma~\ref{lem:select} now gives a simultaneous strategy. For
\pf\ perform the repair \eqref{eq:repair}. On restriction to any
padded finite set, omitted initial mass becomes cash and omitted
labels contribute no gains. These restrictions are saturated and
agree under every further padding. This proves the last assertion.
\end{proof}

Thus maximality among coherent families is equivalent to individual
maximality for a coherent family. Only the initial ceilings are fixed
globally in the e-process case. For example, with fixed weights one
can freeze a coordinate at the first decision date at which its own
price is positive and some other stream has already exceeded two.
This respects padding and \eqref{eq:repair}. For individually maximal
increasing e-process rules the joint \pf\ majorant also gives
$F^S=U_{W^S}$ by Theorem~\ref{thm:inc}. The affine first free
observation is unchanged by this envelope, identifying the same
global first exposures.

\paragraph{A bound without admissibility.}
For any symmetric valid $\ec\to\ec$ rule average a dominating
saturated \pf\ strategy over the finite label permutations, returning
holdings to their original labels. The constraints and wealth are
linear, and each first exposure is at most $1/|S|$. The proceeds of
a share never exceed its largest observed price. On a history whose
deviations are confined to $B$ this gives
\begin{equation}\label{eq:dilution}
 F^S(h)\le 1+\frac{1}{|S|}\sum_{i\in B}
                  \left(\max_{s\le t}x_s^i-1\right)_+ .
\end{equation}
On a countably infinite universe append arbitrarily many unit paths
in \eqref{eq:pad} to obtain $F^B\le1$. Cash therefore dominates even
within increasing rules. By Theorem~\ref{thm:inc} this conclusion
also holds for increasing $\scs,\mc$ input rules with $\ec$ output
under the full-history comparisons of that theorem. Even if padding
is compared only on reachable paths, the bound follows there by
applying \eqref{eq:dilution} to the full-domain majorant.

\paragraph{Symmetric trading rules.}
Several choices illustrate the remaining freedom for TSMs.
The strategy \emph{depart} in \eqref{eq:depart} rebalances after
each observation. A symmetric \emph{switch} can instead invest in
the members of $D^S(h)$ with the most recent first departure, sharing
wealth equally at ties and holding cash when $D^S(h)$ is empty.
It switches to a newly observed departure at a positive price.
A \emph{terminal trade} for a fixed $T\ge2$ holds one in cash until
$T-1$ and uses \eqref{eq:depart} just for the last step. The selection
sets in both variants are permutation equivariant and unchanged by
unit padding. Each reports its full self-financing wealth throughout
and is admissible by Theorem~\ref{thm:sf}. The single dip and rebound
in the last two steps pays two for each. The finite tests in
Appendix~\ref{app:grid} also use an asymmetric switch and a
terminal-only payoff. Erasing preterminal reports there tests
$\ec$ validity and would generally violate \eqref{eq:local}.

\subsection{Padding on a calendar}\label{sec:calendar}

In \DHeide, Definitions~2.5--2.6, deterministic finite active sets
$I_t$ increase to $\calI$. Label $i$ arrives at $a_i=\min\{t:i\in I_t\}$
and $x_s^i=1$ for $s<a_i$. At time $t$ compare $S$ only with
$B=S\cap I_t$. This changes the quantifiers in \eqref{eq:pad}.
A separate change would require validity only on scheduled inputs.

\begin{proposition}[Calendar comparisons]\label{prop:cal}
For individually admissible full-domain rules as in
Theorem~\ref{thm:pad}, one-sided calendar comparisons imply equality
on scheduled histories. The exact test there is agreement of initial
slopes on active labels at a mean root and agreement of the holdings
for the step into each $t\ge1$ on $S\cap I_t$ at the padded past.
For \sfw\ only live coordinates count.
\end{proposition}

\begin{proof}
At the all-one root both wealths are one. Vary each active free price
above and below one to force slope equality. At a fixed root there
is no such test. At the previous date the two portfolios on $S$ and
$B$ reduce by induction to the same portfolio on $S\cap I_{t-1}$,
including its active slopes. Thus their difference at $t$ is linear
in the active increments. Every positive previous price, including
a new unit arrival, can move in either direction, forcing equality
of the corresponding coefficients. At an old zero \pf\ retains the
equal incoming holdings by \eqref{eq:repair}, whereas \sfw\ has no
increment there. If no label is active both wealths are one.
This proves necessity and equality. Conversely equal coefficients
and the preceding reduction propagate equality. If arbitrary
unscheduled pasts are tested inside $B$, the preceding reduction
need not apply. Affinity then requires comparison of both the slopes
and the value at the unchanged next vector for equality.
\end{proof}

Order labels by arrival, breaking ties by index. Tracking the first
member of each set is admissible and calendar-projective, yet every
singleton has weight one. On the actual nested sets a summable bound
survives for \pf. Put $r_i=a_i$ at mean start and
$r_i=\max(1,a_i)$ at unit start. Take the supremum over scheduled
pasts of the exposure of $i$ on its first possible move in $I_{r_i}$,
using the initial slope if $r_i=0$. In any later $I_t$ this exposure
on each such past agrees by Proposition~\ref{prop:cal} and is bounded
by the initial ceiling of $i$ in $I_t$. Taking a common later $t$
for any finite list proves that the suprema sum to at most one.

For a \emph{countably infinite} universe there are arbitrarily many
labels outside each finite $I_t$. Appending such labels to the
active subset in \eqref{eq:dilution} bounds every scheduled symmetric
e-process report by one under calendar projectivity. For an admissible
full-domain \pf\ family every active exposure must vanish, since a
positive one permits an unbounded value at that step. Hence scheduled
wealth is one. If comparisons also cover arbitrary pasts on the active
subset and every finite set eventually becomes active within the
comparison horizon, the bound holds on every past at sufficiently late
dates. Constant continuation of wealth gives it at earlier dates as
well. The one-label identity shows why the calendar argument requires
infinitely many labels.

\begin{proposition}[Validity on the schedule alone]\label{prop:sched}
Suppose only scheduled inputs are tested and compared. For $\ec\to\ec$
use \eqref{eq:gains} with cash and initial slopes of total cost at most
one, slopes allowed only for $r_i=0$. For the step into $t\ge1$ the
holdings must be nonnegative and jointly affordable. They are zero
for $r_i>t$, may be newly bought for $r_i=t$, and cannot exceed their
incoming values for $r_i<t$. The valid reports are precisely the
Borel minorants of such wealth. The admissible reports are exactly the
saturated wealths that retain available old shares at zero. For $\scs,\mc$ inputs use \eqref{eq:sf} freely among
$r_i\le t$, with \eqref{eq:local} on permitted children for $\scs$
output and the corresponding initial test.
\end{proposition}

\begin{proof}
In a probability experiment a coordinate with $r_i>0$ has initial
price one. Its root excesses in \eqref{eq:primal} must all vanish.
The zero increments propagate this through date $r_i-1$. Remove
these excess columns. Conversely a feasible subprobability now
completes by adding a path equal to one until each first move and
zero from that move on. Free initial prices start at zero. For an
initially fixed coordinate this costs exactly the added mass and for
a free coordinate nothing. The added path satisfies the local rows
with zero excess, so addition preserves feasibility. Use the same
completion for $\scs$ and constant allowed prices for $\mc$.

Initial slopes on fixed unit coordinates are cash. Absence of the
excess column at the last dormant parent removes the ceiling into
$r_i$. Earlier positions on deterministic unit increments can be
zeroed. Setting all movable children to zero enforces affordability.
Apply Lemma~\ref{lem:select}, parametrizing new holdings by fractions
of wealth at unit price and old holdings by fractions of incoming
shares. The martingale replacement in Theorem~\ref{thm:sf} preserves
every coordinate still fixed to one.

For sufficiency take the finite-horizon Snell envelopes $Z^i$ of
Theorem~\ref{thm:inc}. For $s<r_i$, $Z_s^i\ge1$ and $\E Z_s^i\le1$
give equality to one almost surely. With $q^-=q(h^-)$ initially $b$,
let $V_s=W_s+q^-\cdot(Z_s-X_s)$. For $q=q(h)$ the next value is
$W_s-q\cdot X_s+q\cdot Z_{s+1}$, so
\[
 \E[V_{s+1}\mid\F_s]\le W_s+q\cdot(Z_s-X_s)\le V_s .
\]
Old holdings cannot increase and the gap for new purchases is zero.
Thus $V\ge W$ is a supermartingale with initial mean at most one.
For $\scs,\mc$ inputs use the conditional argument of
Theorem~\ref{thm:sf}. The repair at old zeros costs nothing and
preserves affordability. The equal-wealth child comparisons in
Theorems~\ref{thm:pf} and \ref{thm:sf}, now varying just the eligible
prices, give maximality. To see reachability for $\ec$, toss an independent coin at each
first-move date, including a free root. For each coordinate first
moving then, follow its prescribed path on success and use zeros
from that date on failure. Choose each success probability positive
with its product with every corresponding path maximum at most
one. Before the toss the coordinate is one if dormant. Conditional
on reaching the toss, every subsequent stopped payment has mean at
most one given the previous observations. All successes have positive
joint probability. For $\scs,\mc$ the balancing splits in
Section~\ref{sec:model} preserve dormant prices.
\end{proof}

Here a symmetric $\ec$ rule can be nonconstant. Take the first possible
move $r=\min_{i\in\calI}r_i$ in the universe and $m=|I_r|>0$.
Report one until $r$, then use
\[
          \left(1+\frac1m\sum_{i\in S}(z_i(t)-1)\right)_+ ,
 \qquad z_i(t)=\text{first positive }x_s^i\text{ on }[r,t],
\]
with $z_i(t)=0$ if none exists. On the schedule at most $m$ labels
can move at $r$. Clipping is redundant. Buy $1/m$ of each eligible
label, then freeze at its first positive value, retaining the shares
through zeros. Proposition~\ref{prop:sched} proves admissibility and
the formula respects unit padding. Off schedule make all $|S|>m$
prices simultaneously zero or two equiprobably at $r$, unrevealed
beforehand. Expected payment is $(1+|S|/m)/2>1$. This explains the
importance of full-domain validity in Theorem~\ref{thm:pad}.

\section{The sharp expected maximum FDP}\label{sec:risk}

\subsection{A finite program for all family sizes}

Fix $K$ hypotheses, of which $K_0=k\ge1$ are true, and write
$L=K-k$. Under the law considered the true inputs are jointly valid
e-processes. The $L$ false inputs are unrestricted nonnegative adapted
processes. Their observations belong to the common filtration.
Write $N$ for the true set and
\[
 V_j(n)=\max_{s\le n}X_s^j,\qquad V_j=\sup_n X_n^j,\qquad
 p_j(n)=1\wedge V_j(n)^{-1},\qquad 1/0=\infty .
\]
Fix $0<q<1$ and $\lambda=K/q$. A set $R$ is self-consistent at $n$
if $p_j(n)\le q|R|/K$ for every $j\in R$ \cite{br}. Its loss is
$\FDP_N(R)=|R\cap N|/(|R|\vee1)$. Let $\mathcal S_n$ contain all
such sets, including the empty set. Their union is self-consistent,
since enlarging the set relaxes the threshold. It equals the
Benjamini--Hochberg (BH) rejection set $R_n^{\rm BH}$ \cite{bh}.
Its size is the largest $r$ for which at least $r$ values are at most
$qr/K$, with default zero.

Use $z_i^*$ for the $i$th largest of the $k$ true coordinates. Define
\begin{equation}\label{eq:loss}
 H(z)=\max\left(\{0\}\cup
 \left\{\frac{i}{r}:1\le i\le k,\ i\le r\le i+L,\ z_i^*\ge1/r
 \right\}\right).
\end{equation}
Form a finite tree of words in the $k$ true labels. Each label can
occur $K$ times, at successive levels $1/K,\ldots,1$ in order of
decreasing integer denominator.
The vector $z(w)$ of last levels after a word $w$ has zero entries
for absent labels. At a nonempty prefix $u$ let $j(u)$ be its last
letter and $y(u)$ its new level. Each prefix, including the empty
word, is a possible endpoint. Write $u\preceq w$ for the prefix order
and omit the empty prefix in purchase sums.

\begin{theorem}[Exact SupFDR program]\label{thm:risk}
The two worst-case risks
\[
 \sup_{\rm laws}\E\sup_n\FDP_N(R_n^{\rm BH})
 \quad\text{and}\quad
 \sup_{\rm laws}\E\sup_n\max_{R\in\mathcal S_n}\FDP_N(R)
\]
agree. Their common value is the minimum
\begin{equation}\label{eq:risklp}
\begin{aligned}
 &c+\frac{q}{K}\sum_{j=1}^k b_j\\
 &\sum_{\substack{u\preceq w\\ j(u)=j}}a(u)\le b_j
                         &&(w,\ j\le k),\\
 &c+\sum_{u\preceq w} a(u)y(u)\ge H(z(w)) &&(w),\\
 &c,\ b_j,\ a(u)\ge0 .
\end{aligned}
\end{equation}
The same value is sharp over adapted choices of self-consistent
reports. Replacing $H$ by $\ind_{\{H\ge x\}}$, $0<x\le1$, gives
the sharp probability of ever attaining FDP at least $x$.
\end{theorem}

\begin{proof}
A report of size $r$ with $i>0$ true rejections entails
$i\le r\le i+L$ and $V_i^*\ge\lambda/r$ among the true coordinates,
since $\lambda/r>1$. Thus the whole path of losses is bounded by
$H(V/\lambda)$, using only the true $V$ in this expression.

\emph{Charging all purchases on a coordinate together.}
Put $s=(1-\epsilon)\lambda$ for $0<\epsilon<1$. At each physical date
$n$ append every as yet unrecorded level $y$ reached by a true
coordinate at price $sy$ or higher. Use a fixed order of labels and
increasing levels within each label. Multiple letters in one update
are all simulated after observing that update. Every hit needed by
\eqref{eq:loss} is included even if the original supremum is unattained.
Any extra hits can only raise the payoff. There are at most $kK$
letters, so the eventually recorded word has a cover in
\eqref{eq:risklp}.

Let $A_{jn}$ be the sum of \emph{all} purchases $a(u)$ on true label
$j$ simulated at date $n$. Then $A_{jn}$ is $\F_n$-measurable and
$\sum_n A_{jn}\le b_j$ pathwise. Apply \eqref{eq:tonelli} once to
this whole sequence for each $j$. On the realized word,
\begin{equation}\label{eq:purchase}
 \E\sum_{u:\,j(u)=j} a(u)y(u)
 \le \frac1s\,\E\sum_n A_{jn} X_n^j
 \le \frac{b_j}{s}.
\end{equation}
The deterministic budget is essential because purchases are chosen
after seeing the observations. Add cash, sum over $j$, and let
$\epsilon\downarrow0$. This proves the upper bound.

\emph{The dual endpoint law.}
At each letter display its new level on that label, zero on the
others. A word ends by emitting blanks with all displays zero and
without an advance termination signal. A unit budget on label $j$
is a mixture of ordinary stopping policies on this tree. Stop at
the first cumulative purchase reaching a level uniform on $(0,1]$,
or never. Its expected display conditional on each endpoint is the
sum of the weighted levels there. Conversely a deterministic policy
can spend its unit at a single paying prefix along any path. Stopping
at a zero display can be replaced by never buying on that subtree.
There are finitely many pure policies. Scaling by $b_j$ turns the
cover into a finite program with a cash column costing one and stop
columns costing $q/K$.

Duality now maximizes $\sum_w \pi_w H(z(w))$ over nonnegative
endpoint masses of total at most one, with each true label's optimal
expected stopped display at most $q/K$. Both programs are feasible
and bounded. Pad to total mass one at the empty word. Explicitly,
if $m(u)=\sum_{w\succeq u}\pi_w$, the mass-weighted stopped values
are given from leaves upwards by
\begin{equation}\label{eq:wordstop}
 D_j(u)=\max\left\{
 m(u)y(u)\ind_{\{j(u)=j\}},\ \sum_{v:\,v^-=u}D_j(v)
 \right\}.
\end{equation}
At the empty word use zero for the first term. The first term counts
the whole subtree mass. Continuing past an endpoint there pays zero
on its terminating part. Unlike the reporting experiment in
Section~\ref{sec:tree}, there is no flag announcing the endpoint at
the paying letter.

\emph{Realizing the law by BH.}
Sample the word privately, emit the true displays multiplied by
$\lambda$ in their natural filtration and pad with blanks. Start
at a deterministic unit root. Every future stopped true payment
has expectation at most $\lambda q/K=1$ by \eqref{eq:wordstop}.
A root stop gives one and the root reveals no information. Keep all
false streams at one through the deterministic last possible letter
time $kK$. At the next tick choose a maximizing pair $(i,r)$ in
\eqref{eq:loss} from the records by a fixed tie rule, if $H>0$, and
make exactly $r-i$ false streams jump to $\lambda$. Otherwise make
no jump. This decision uses only past data. No information about
termination has been disclosed early.

The $i$ qualifying true labels and the $r-i$ raised false labels
form a self-consistent set. BH therefore selects some $s'\ge r$
labels, at most $r-i$ of them false, since all remaining false
$p$-values equal one. Its loss is at least
$1-(r-i)/s'\ge i/r$. The unit root cannot create an additional
qualifying true record since $1/\lambda<1/K$. The pathwise upper
bound thus gives equality. BH is itself adapted, and the same argument
works for the threshold payoff. Since the FDP takes only finitely many values, an exceedance of
the indicated weak threshold by the supremum is attained at a finite
date.
\end{proof}

\subsection{Reciprocal targets and the global null}

Let $T_k(v)=\max_{i\le k}i v_i^*$ be the Simes statistic
\cite{simes}. In the normalization of \TGD, Definition~4.1, let
$\kappa_k=\sup_{t>0,\,{\rm laws}} (t/k)\Prob\{T_k(V)\ge t\}$.
For $x=1/j$ with integer $j\ge1$ and $jk\le K$, the largest eligible
size with $i/r\ge x$ is $r=ji$, since $(j-1)i\le L$. Consequently
\begin{equation}\label{eq:tail}
 \{H(V/\lambda)\ge x\}=\{T_k(V)\ge xK/q\},\qquad
 \sup_{\rm laws}\Prob\{\sup_n\FDP_N(R_n^{\rm BH})\ge x\}
 =\min\left(1,\frac{qk\kappa_k}{xK}\right).
\end{equation}
This attains the bound of \TGD, Theorem~7.2, with $m_x=k$.

For completeness, the sharp tail at every scale follows directly
from the same tree. Use levels $1/i$ in the order $i=k,\ldots,1$
and minimize $\max_j D_j(\varnothing)$ over probability laws supported
on words with $T_k(z)\ge1$. Denote the minimum by $\delta$. It exists
by compactness and is positive since the first paying letter has
level at least $1/k$ and one label occurs first with probability at
least $1/k$. If $T_k(V)\ge t$ has probability $p>0$, form the word
at scale $(1-\epsilon)t$ as above and condition its law on that
event. Every fixed word policy on a label has conditional expected
display at most $1/[p(1-\epsilon)t]$ by nonnegativity and
\eqref{eq:purchase} before conditioning. Hence $p\le1/(t\delta)$ in
the limit. Conversely activate an optimal law with probability
$\min(1,1/(t\delta))$ and otherwise emit blanks. Scaling by $t$ gives
valid e-processes and guarantees success on activation. Thus
$\kappa_k=1/(k\delta)$ and the sharp tail is
$\min(1,k\kappa_k/t)$. This proves \eqref{eq:tail} using
Theorem~\ref{thm:risk}. For $L=0$ the payoff itself is the Simes
indicator and the sharp risk is $\min(1,q\kappa_K)$.

For example, at $K=100$ the pairs $(x,k)=(0.04,4),(0.05,5)$ have
$xK=k$. With that true count fixed, the level giving exceedance
probability $\alpha=1/20$ is $q=\alpha/\kappa_k$. Substituting
$\kappa_4=1920/1193$ \cite{he} and
$\kappa_5=79293900000/46996167149$ \cite{qian} gives
$1193/38400$ and $46996167149/1585878000000$, respectively. The true-count restriction is essential to these
calibrations.

\subsection{Two true hypotheses and one false hypothesis}

\begin{corollary}[Five linear pieces]\label{cor:five}
For $k=2,L=1$ the sharp risk in Theorem~\ref{thm:risk} is the lower
envelope of the five lines $c+(2q/3)b$ in Table~\ref{tab:lines}.
The best multiplier of $qk/K$ uniform over $0<q<1$ is $41/24$, and
the risk on $0<q\le2/3$ is $41q/36$.
\end{corollary}

\begin{table}[htbp]
\centering
\caption{Exact risk and hedge parameters. The price of cash is one,
and $b$ is the budget on each true label. The endpoints at zero and
one are limits.}\label{tab:lines}
\setlength{\tabcolsep}{9pt}
\begin{tabular}{@{}cccccc@{}}
\toprule
Piece & Range of $q$ & $c$ & $b$ & Left risk & Right risk\\
\midrule
1 & $[0,2/3]$     & $0$     & $41/24$ & $0$     & $41/54$\\
2 & $[2/3,5/6]$   & $13/54$ & $7/6$   & $41/54$ & $8/9$\\
3 & $[5/6,7/8]$   & $1/3$   & $1$     & $8/9$   & $11/12$\\
4 & $[7/8,15/16]$ & $19/36$ & $2/3$   & $11/12$ & $17/18$\\
5 & $[15/16,1]$   & $2/3$   & $4/9$   & $17/18$ & $26/27$\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{Certificates for Table~\ref{tab:lines}. Divide the five
purchase columns by 72. Divide the five endpoint columns by the
denominators in the last row, then mix each law equally with its
label swap. A purchase is made on the last letter of its row.}
\label{tab:fan}
\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}lcrrrrr@{\qquad}rrrrr@{}}
\toprule
 & & \multicolumn{5}{c}{Purchases}
    &\multicolumn{5}{c}{Endpoint masses}\\
\cmidrule(lr){3-7}\cmidrule(l){8-12}
$w$ & $H$ & 1 & 2 & 3 & 4 & 5 & 1 & 2 & 3 & 4 & 5\\
\midrule
 X & $0$ & 45 & 32 & 24 & 12 & 0 & 0 & 0 & 0 & 0 & 0 \\
 XX & $1/2$ & 42 & 16 & 16 & 12 & 16 & 3 & 0 & 0 & 0 & 0 \\
 XXX & $1$ & 36 & 36 & 32 & 24 & 16 & 3 & 3 & 3 & 3 & 0 \\
 XXY & $2/3$ & 108 & 36 & 24 & 0 & 0 & 0 & 1 & 1 & 0 & 0 \\
 XXYX & $1$ & 0 & 24 & 24 & 24 & 16 & 0 & 0 & 0 & 3 & 0 \\
 XXYY & $1$ & 15 & 48 & 48 & 48 & 32 & 0 & 2 & 2 & 6 & 0 \\
 XY & $2/3$ & 99 & 60 & 48 & 18 & 0 & 1 & 1 & 2 & 4 & 1 \\
 XYX & $2/3$ & 48 & 48 & 48 & 24 & 16 & 0 & 0 & 0 & 0 & 0 \\
 XYXX & $1$ & 0 & 0 & 0 & 12 & 16 & 0 & 0 & 0 & 0 & 2 \\
 XYXY & $1$ & 0 & 0 & 0 & 24 & 32 & 0 & 0 & 0 & 0 & 2 \\
 XYY & $2/3$ & 0 & 0 & 0 & 12 & 16 & 1 & 1 & 0 & 0 & 0 \\
 XYYX & $1$ & 48 & 48 & 48 & 36 & 32 & 0 & 0 & 2 & 4 & 2 \\
 XYYY & $1$ & 24 & 24 & 24 & 18 & 16 & 1 & 1 & 2 & 4 & 2 \\
\midrule
\multicolumn{2}{@{}l}{Divisor} &72&72&72&72&72&9&9&12&24&9\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
The levels of each true label X or Y are $1/3,1/2,1$. The payoff is
one for a high hit or two middle hits. Failing this, it is $2/3$ for
two low hits, $1/2$ for a middle hit alone and zero otherwise. These
are exactly the four possibilities in \eqref{eq:loss}. By symmetry
one may average any hedge with its label swap to use a common budget,
then specify it on words starting with X. No further purchase is
needed once the payoff reaches one. Branching on the next label from
each remaining prefix gives the thirteen rows of Table~\ref{tab:fan}.

For each integer column $A$, charge $A(u)$ to the last label at
prefix $u$ and add $A(u)y(u)$ to revenue. On the $n$th occurrence
of that label, $y(u)=1/(4-n)$.

For either label the maximum cumulative expenditures
across the five columns are $(123,84,72,48,32)$, exactly $72b$.
The revenue plus $72c$ exceeds or equals $72H$ in each row. For
example, in column one, XX yields $45/3+42/2=36$ and XXY adds
$108/3=36$. For an explicit check of all the inequalities, multiply
the slack $c+\sum_{u\preceq w}a(u)y(u)-H(z(w))$ by $432$.
The nonzero rows are given below in column order.
\[
\begin{array}{c|rrrrr}
 \mathrm{X}&90&168&192&252&288\\
 \mathrm{XX}&0&0&24&72&120\\
 \mathrm{XXY}&144&0&0&0&48\\
 \mathrm{XXYY}&45&0&0&0&0\\
 \mathrm{XYX}&144&144&144&72&48\\
 \mathrm{XYY}&0&0&0&36&48
\end{array}
\]
This verifies the five upper bounds.

For the lower bounds, first use the integer mass columns without
swapping or dividing. Their totals are the divisors
$d=(9,9,12,24,9)$. Recursion \eqref{eq:wordstop} at the first X
gives the following pairs of stopped values and sums of mass times
payoff, respectively.
\[
\begin{array}{c|ccccc}
 &1&2&3&4&5\\ \hline
 (D_{\rm X},D_{\rm Y})&(3,1)&(3,2)&(4,3)&(8,7)&(3,3)\\
 \sum_w \pi^{\rm int}_w H(z(w))&41/6&8&11&68/3&26/3
\end{array}
\]
For example in the first column stopping X at XX pays $6/2=3$,
equal to continuing to XXX. Stopping Y at XY, XYY or XYYY gives
the same value one on that subtree. The first letter distinguishes
the two orientations, so each normalized symmetrized stopped cost
is $(D_{\rm X}+D_{\rm Y})/(2d)$, namely
$2/9,5/18,7/24,5/16,1/3$. These equal the respective right endpoints
divided by three. Dividing the last row by $d$ gives the right risks
in Table~\ref{tab:lines}. At zero use the empty word.

Mix adjacent normalized endpoint laws linearly in $q$ before scaling
the displays. Each stopping policy gives a linear inequality, so all
budgets interpolate. Expected payoff equals the chord, which agrees
at both ends with the indicated feasible line and hence throughout.
This proves the lower envelope. The first line bounds the entire
curve and is attained initially, giving the uniform multiplier.
\end{proof}

The endpoint $26/27$ is the left limit. At $q=1$ BH always
rejects all three and has loss $2/3$. In the units of \TGD,
Section~7.4, the new multiplier satisfies
\[
              \frac{41}{24}>H_2=\frac32>\kappa_2=\frac43 .
\]
Here $H_2$ is the harmonic correction of Hommel \cite{hommel}, and
$\kappa_2$ is the joint Simes correction of \TGD, Example~5.9,
also used by \citet{qian}. To check the latter directly, at levels
$1/2,1$ the first low letter followed by either the same label or the other
label forces Simes success. Use the two continuations equiprobably
and symmetrize. Before symmetrization the stopped costs are $1/2,1/4$.
Conversely buy $2/3$ at the first low letter, then $2/3$ at its high
hit or $4/3$ at the other low hit, whichever comes first. This covers
one with budgets $4/3$ each, forcing $\delta\ge3/8$ and proving
equality. The varying FDP payoff assigns positive value even to prefixes
where the Simes event for the true hypotheses has yet to occur.

\clearpage
\section{Projective online testing with a shared control}\label{sec:online}

Return to a countably infinite universe and finite deterministic
active sets $I_t$ increasing to it. Let $H_i$ be the component nulls
and $H_S=\bigcap_{i\in S} H_i$. The global filtration contains all
data and decisions. Assume $M_{i,0}=1$, $M_{i,t}=1$ before activation,
and $M_i$ is a TSM in this filtration under every law in $H_i$.
For every finite $S$ start $W_0^S=1$ and apply the departure rule
\eqref{eq:depart} to $(M_i)_{i\in S}$, including $W^\varnothing=1$.

For a collection $E$ of intersection certificates and $0<\alpha\le1$
define the dynamic e-closure of \DHeide\ by
\begin{equation}\label{eq:closure}
 \calR_t(E)=\left\{R\subseteq I_t:
 \frac{|S\cap R|}{|R|\vee1}\le\alpha E_t^S
 \ \text{for all }\varnothing\ne S\subseteq I_t\right\}.
\end{equation}
For a fixed law let $N$ be its entire set of true nulls, possibly
infinite, and $L_t(E)=\max_{R\in\calR_t(E)}\FDP_N(R)$.
The maximum is well defined since the empty set qualifies.

\begin{theorem}[Symmetric projective TSM closure]\label{thm:online}
The collection $W$ is symmetric and projectively consistent.
For each nonempty finite $S$ it is a TSM under $H_S$ and its merger
is admissible on reachable histories in the universal unit-start
causal TSM class. In particular, the construction applies to the
Gaussian shared-control experiment of \DHeide, Section~5.1. For every
almost surely finite global stopping time $\tau$,
\begin{equation}\label{eq:stopped}
                          \E L_\tau(W)\le\alpha .
\end{equation}
For a nondecreasing adjuster $A:[1,\infty]\to[0,\infty]$ satisfying
$\int_1^\infty A(x)x^{-2}\,\td x\le1$, set for every finite $S$
\begin{equation}\label{eq:adj}
         \widetilde W_t^S=A\left(1\vee\max_{u\le t}W_u^S\right).
\end{equation}
These are projectively consistent, time-nondecreasing intersection
e-processes with bookkeeping value $A(1)$. Their closure is setwise
persistent and controls simultaneous SupFDR,
\begin{equation}\label{eq:sup}
 \calR_t(\widetilde W)\subseteq\calR_u(\widetilde W)\quad(t\le u),
 \qquad \E\sup_t L_t(\widetilde W)\le\alpha .
\end{equation}
The raw closure can violate the latter risk bound.
\end{theorem}

\begin{proof}
For each fixed intersection, the eligible set is known at $t$. On
$\{M_{i,t}>0\}$ the conditional mean of the next ratio is at most
one under $H_S$. Nonnegative conditional integration of the equally
weighted returns proves the supermartingale inequality, including
unbounded holdings. Cash covers the empty eligible set. Wealth zero
stays zero. A coordinate that returns to one after a deviation is
still eligible, whereas a zero price is excluded and under its null
is absorbing almost surely. These conventions define a Borel rule
even off the null support.

Permutation invariance follows from \eqref{eq:depart}. Every label
outside $I_t$ has an entirely unit path through $t$, so for every
$u\le t$,
\begin{equation}\label{eq:prefixpad}
                    W_u^S=W_u^{S\cap I_t}.
\end{equation}
This is the prefix equality underlying \DHeide, Definition~2.6, including
the empty restriction. Admissibility follows from
Theorem~\ref{thm:sf}. Directly, on a finite martingale tree realizing
a specified reachable history, every self-financing step has equality
of conditional means. A universal pointwise improvement strict on
that history would have expectation above one at its date. This
argument concerns universal evidence mergers. The Gaussian application
below uses only their validity.

\emph{Shared control.}
Index fresh updates by $t\ge1$ after a pre-data root. Conditional on
$\F_{t-1}$, let $C_t\sim N(0,1)$ and the active $X_{i,t}\sim
N(\mu_i,1)$ be mutually independent, with the same $C_t$ used for
every comparison. For $H_i=\{\mu_i\le0\}$ and fixed $\lambda_i>0$,
use the contrasts and multipliers
\[
 Z_{i,t}=\frac{X_{i,t}-C_t}{\sqrt2},\qquad
 \frac{M_{i,t}}{M_{i,t-1}}
      =\exp\{\lambda_i Z_{i,t}-\lambda_i^2/2\}
       \quad(t\ge a_i,\ t\ge1).
\]
Each conditional contrast is $N(\mu_i/\sqrt2,1)$ and two active
contrasts have correlation $1/2$ from the common control. Integrating
the exponential gives conditional mean $\exp(\lambda_i\mu_i/\sqrt2)
\le1$ under $H_i$, as in \DHeide, Proposition~5.1. The first active
multiplier is positive and differs from one almost surely. The first
return earned is the \emph{next} one. With one active arm the second
update can exceed any fixed threshold with positive probability.
Freezing after only one observation supplies no such return.

\emph{Localization at a fixed intersection.}
For a deterministic $n$ use $J_n=N\cap I_n$. On $\{\tau\le n\}$
the closure constraint at $N\cap I_\tau$, together with
\eqref{eq:prefixpad}, gives
\[
       \ind_{\{\tau\le n\}}L_\tau(W)
              \le \alpha W^{J_n}_{\tau\wedge n}.
\]
When no true null is active the loss is zero. The right side uses
the fixed finite intersection $J_n$, with cash if it is empty.
Optional sampling followed by monotone convergence on the left proves
\eqref{eq:stopped}. This is the localization in \DHeide, Theorem~3.6.

\emph{Adjustment and persistence.}
For each nonempty $S$ under its intersection null, let
$V^S=1\vee\sup_t W_t^S$. Stopping at a level just below $x$ and then
taking limits gives $\Prob(V^S\ge x)\le1/x$ for $x\ge1$
\cite{ville}. Thus $V^S$ is stochastically dominated by $1/U$ for
uniform $U$ on $(0,1)$. Monotone quantile coupling and nonnegativity
give
\[
         \E A(V^S)\le \E A(1/U)
                    =\int_1^\infty A(x)x^{-2}\,\td x\le1.
\]
This works without continuity of $A$. The one random variable
$A(V^S)$ dominates all stopped adjusted reports, giving the
running-maximum adjustment \cite{dawid}. Prefix equality
\eqref{eq:prefixpad} passes to the maxima and gives the empty value
$A(1)$, which may be zero.

At every $t\le n$ we have $L_t(\widetilde W)\le
\alpha\widetilde W_n^{J_n}$ by projectivity and time monotonicity,
again with zero loss if $J_n$ is empty. Take the maximum through $n$,
expectations and then the increasing limit. For persistence, a later
constraint on an old $R$ has the same numerator at the old date upon
restricting its intersection to the then active set. For an empty
restriction this numerator is zero. Otherwise projectivity gives
the old bound and time monotonicity preserves it. This proves
\eqref{eq:sup}, as in \DHeide, Proposition~4.12 and Theorem~3.7.
Individual choices from the families need not be nested.
A time-nondecreasing TSM is almost surely constant in time under
each law of its null, since every nonnegative increment has expectation
at most zero. Changes confined to alternatives are consistent with
that assertion.

\emph{Failure for the raw wealth.}
At $\alpha=1/2$ take one true and one false arm, both active, with
paths
\[
       (1,1/2,1/2,B),\qquad (1,2,6,12),
\]
where $B$ is a fair bit revealed only at the final update. Hold all
values fixed thereafter. The true path is a TSM. At date two the true,
false and pair wealths are $1,3,2$, respectively, certifying the
full set with FDP $1/2$. At date three they are $2B,6,2(B+1)$.
On heads the true singleton is certified and on tails no set with
a true rejection qualifies. The earlier dates have zero loss.
The expected supremum is therefore $(1+1/2)/2=3/4$.
\end{proof}

For an exact example with arrival and adjustment, use the three paths
$(1,1/2,B,B)$, $(1,2,10,10)$ and $(1,1,1,2)$ with only the first
null true, $B$ fair and first revealed at date two, and the third arm
arriving at date three. With $A(x)=2\,\ind_{\{x\ge2\}}$ and
$\alpha=1/2$, the adjusted true singleton is zero until date two and
then $2B$. On heads the true singleton can be rejected at date two
because the pair wealth is $(2+5)/2$. It remains certified at arrival.
On tails every true rejection is excluded. The expected maximum loss
equals $1/2$. In particular it matters that adjustment is applied to
each merged intersection, including its bookkeeping extension.

The freedom to use ratios in \eqref{eq:depart} explains why the
rigidity of \DHeide, Corollary~4.13, does not extend to these causal TSM
inputs. An arbitrary e-process may follow the deterministic dip from
Section~\ref{sec:classes}. Adjusting a local running maximum can
supply global e-validity without the conditional mean inequality
needed for ratios. For a fixed family, arithmetic means as in \DHeide,
Section~6, work for general global e-processes, but adding a unit
stream changes their denominator.

Two one-sided Gaussian streams satisfy the conditional positive
quadrant dependence hypothesis of \TGD, Proposition~2.6. Gaussian
regression of one contrast on the other has positive slope. Its
conditional upper-tail probability and an upper-tail indicator of
the regressor are increasing functions of the same variable, hence
have nonnegative covariance by the independent-copy identity.
The multipliers preserve order and dormant steps are constant.
The two-sided designs in \TGD, Section~8, require separate analysis.

\section{Exact verification}\label{sec:verification}

The code archive accompanying this paper contains the program and the
Lean sources named below. The exact rational verifier
\texttt{verify\_paper2.py} solves the 208
experiments in Appendix~\ref{app:grid} and checks \eqref{eq:four}
and both closure examples. It compares \eqref{eq:loss} with BH over
all 69 prefixes, verifies the hedges and endpoint laws, and solves
the linear program at the knots and midpoints.

The pure-kernel Lean 4.37.1 proofs in \texttt{lean4\_simes/Simes}
use no Mathlib, \texttt{sorry} or \texttt{native\_decide}. Their
only axioms are \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}.

In \texttt{MonotonePF.lean}, the proof of
\texttt{Simes.PF.monotone\_pf\_refutation} rules out a unit budget.
The module proves monotonicity of the rational capped example,
domination by freezing and the tight price $6/5$ on the four-row
grid \eqref{eq:four}.

In \texttt{SupFDR.lean}, \texttt{Simes.FDP.supfdr\_five\_pieces}
establishes the five rational segments, including the multiplier
$41/24$, by a stopping inequality on the thirteen-prefix fan, five
endpoint laws, explicit hedges and interpolation. The stochastic
equivalence with SupFDR and the BH realization are proved on paper
in Theorem~\ref{thm:risk}.

\clearpage
\appendix

\section{Finite rational experiments}\label{app:grid}

We give the tables and short certificates for the 208 stopped-tree
optima. This also specifies two limitations of finite price grids.
Use the full product of $\{0,1,2\}$ on each coordinate at dates
zero, two and three and $\{0,1/2,1,2\}$ at date one. At unit start
restrict just the root. Cross $K=1,2$ with $T=2,3$ and unit and
mean starts. The largest forest has
$9(1+16+16\cdot9+16\cdot9^2)=13113$ histories. A report specified
through an earlier last date is held fixed thereafter. There are
seven common tables for each input type and experiment, plus the
gap table when $K=2$ and the late trade when $T=3$. Two further
tables use only $\ec$. Thus there are $3(7\cdot8+4+4)+2\cdot8=208$
values, in addition to the four-row price \eqref{eq:four}.

\begin{table}[htbp]
\centering
\caption{Worst stopped expectations on the product grids. Entries
agree for the two horizons where both apply. A dash means the table
was tested only for e-process inputs.}\label{tab:grids}
\begin{tabular}{@{}llccc@{}}
\toprule
Payment & Case & $\ec$ & $\scs$ & $\mc$\\
\midrule
Switch, depart & $K=1$ & $5/2$ & 1 & 1\\
Terminal & $K=1$ & 2 & 1 & 1\\
Switch, depart, terminal & $K=2$ & 4 & 1 & 1\\
Reset & unit start & 1 & 1 & 1\\
Reset & mean start & $3/2$ & $3/2$ & $3/2$\\
Freeze, hull & both & 1 & 1 & 1\\
Erased, repaired & both & 1 & --- & ---\\
Short & both & 2 & 2 & 1\\
Grid gap & $K=2$ & $16/15$ & 1 & 1\\
Late trade & $T=3,\ K=1$ & $3/2$ & 1 & 1\\
Late trade & $T=3,\ K=2$ & $5/4$ & 1 & 1\\
\bottomrule
\end{tabular}
\end{table}

The verifier eliminates $m_h$ in \eqref{eq:primal}. Each payment
column contains a unit in the mass row, the root prices and all
successive increments in the corresponding ancestor rows. Each
excess column contains $1,-1$ at its parent and own row. For
$\mc$ duplicate the internal inequalities with opposite signs.
The slack basis is feasible. Rational pivots give masses, excesses
and dual prices. Checking every row, column and sign and equality of
objectives certifies optimality. A separate pass starts from the
reporting masses, recomputes the Snell values or continuing means,
and reconstructs wealth from the holdings. We describe matching
bounds directly below. Unless specified, lower witnesses use the
unit root, which the mean model also allows. Constant unit paths
witness the entries equal to one, using an early stop where needed.

\paragraph{Switch, terminal and depart.}
With two inputs report $X_t^1$ through date one and then
$X_1^1 X_2^2/X_1^2$. With one input report cash through date one
and then $X_2^1/X_1^1$. In the grid switch a zero denominator gives
zero. The terminal table pays this switch only at $T$ and zero before.
The grid depart table holds one in cash except for applying
\eqref{eq:depart} on the step from one to two, then keeping its
proceeds. All three are covered by affordable trades on $\scs,\mc$
inputs. Retaining cash at a zero switch denominator would remove
the discard. The two-input switch specifies a distinguished first
label, and at a unit root the terminal-only report can rise from
zero to one even on the constant path.

For one input the ratio at a positive price is at most $2y$ for
$y=X_2^1$, and $2y\le1+3y/2$ on this grid. The latter cover, held
through date two and then frozen, includes the early cash reports
and the cash case of depart. On equiprobable post-root paths
$(1/2,2)$ and $(0,0)$ the high branch pays four. Stop at date one
on the low branch for the stopped value $5/2$, or wait on both
for terminal value two. The input has future stopping cost one.
For two inputs four shares of the first frozen at date one cover
the switch. With probability $1/2$ take
$(2,1/2)\to(0,2)$, otherwise zeros. The two future stopped costs
are one and the switch pays eight on the first branch. For depart
all returns are at most four. Alternate with equal probabilities
which label follows $1/2\to2$, the other following $0\to0$.
Both inputs are e-processes and depart pays four surely.

\paragraph{Reset, freeze, hull and repair.}
Reset reports one initially and $X_t^1$ subsequently. The unit-root
cover is the first input. At mean start $1+X_t^1/2$ covers all
reports. Let the initial price be zero or two equiprobably, holding
it fixed. Stop immediately at zero and later at two to attain $3/2$
even for $\mc$. Freeze tracks the first input until the first
positive date at which the last coordinate equals $1/2$ or the first
is at least two, locking in that value. Hull is \eqref{eq:hull}
with its earlier reports. Erased freezes the first coordinate at
date one, and repaired waits from date one for its first strictly
positive price, marking the current price while waiting. The latter
strictly improves the former on a revival. Their unit costs follow
from their stopping descriptions, as does the upper bound for hull
by its freezing majorant.

\paragraph{Short and late trade.}
Short pays one except that from date two it pays $2-X_2^1$ when
$X_1^1=1$. This is nonnegative on the grid. The conditional mean
at that switch is one for $\mc$. The bounded payoff two is attainable
by a deterministic drop to zero for $\scs$ and $\ec$. Extending the
price range would invalidate the short position.

For the late trade with two inputs hold half cash and half the first
input through date one, then keep $w=(1+X_1^1)/2$ in cash at date
two. If $X_1^1=0$ and $X_2^2>0$, invest $w$ in the second coordinate
for the last step. For one input use cash $w=1$ throughout until
that same trade with the sole coordinate, requiring a revival at
date two. Both strategies are affordable. For one input
$1+X_t^1/2$ covers the reports since every positive date-two price
is at least one and the final price at most two. Use post-root paths
$(0,1,2)$ and $(0,0,0)$ equiprobably. With two inputs the cover
$1+X_t^1/4$ frozen at date one dominates $w$ and the switched
payment, which is at most one when $X_1^1=0$. Use the equiprobable
post-root paths
\[
 (0,1)\to(0,1)\to(0,2),\qquad
 (2,0)\to(0,0)\to(0,0).
\]
The coordinate stopping costs are one and the final payments are
one and $3/2$.

\paragraph{A missing price and the increasing grid gap.}
Through date one report $A(a,b)=(1+2a+2b)/5$ at the current vector.
At date two use $(a,b)=(X_1^1,X_1^2)$ and $(y,z)=(X_2^1,X_2^2)$
to report
\begin{equation}\label{eq:gap}
                 \frac45\ind_{\{a\ge1/2\}}
                      \ind_{\{y\ge2\ \text{or}\ z\ge1\}} .
\end{equation}
The table is increasing. On $\scs$ inputs and $a\ge1/2$, the
conditional union bound gives at most $(4/5)\min(1,a/2+b)$.
For $b=0$ this is at most $2a/5$, for $b=1/2$ at most
$(2+2a)/5$, and for $b\ge1$ at most $4/5$. Each is at most $A$
at the corresponding grid prices. The earlier reports satisfy the
supermartingale bound by affinity. Hence the $\scs,\mc$ prices are
one.

For $\ec$ take mass $2/3$ at $(1/2,1/2)$, continuing to $(2,0)$ or
$(0,1)$ with conditional probabilities $1/4,3/4$. Stop the other
mass equally at $(2,1)$ and $(2,2)$. The continuing Snell vector is
$(1/2,3/4)$, giving total coordinate costs
$(2/3)(1/2)+2/3=1$ and $(2/3)(3/4)+3/6=1$. Expected payment is
$(2/3)(4/5)+(7/5+9/5)/6=16/15$.
The matching \pf\ starts with $1/3+a/3+2b/5$ at current prices,
exceeding $A$ by $(2-a)/15$. At date one if $a\ge1/2$ keep shares
$1/5,2/5$ and freeze the rest. Cash is at least $1/3+2a/15\ge2/5$,
so either hit suffices. Otherwise freeze everything. Freeze any
remaining shares at date two. The missing price $3/4$ explains why
the dominating process used in Theorem~\ref{thm:inc} need not live
on the grid.

\section{What the stopping decision observes}\label{app:seed}

Use a standard Borel seed space $(\mathcal U,\mu)$ and a jointly
Borel rule $F(u,h)$. The seed $U$ is independent of the \emph{whole
base experiment}, including extra filtration information. We take
mean or unit starts. Reporting $\bar F(h)=\int F(u,h)\,\td\mu(u)$
or testing the randomized payment only at base stopping times gives
exactly the deterministic $\ec$ test for $\bar F$, by Tonelli.
Validity makes the integrals finite at reachable histories by the
positive-atom construction. If the seed is public from time zero, a
mixture of valid deterministic rules still works by taking sections
of stopping times.

Two examples show what can change with public observation. Give two
equally likely seeds the reports $(2,0)$ and $(0,2)$ through date one.
Their mean report is one, but public stopping pays two surely.
Conversely start at zero, and at date one pay two on seed one if
$X_1^1\le1/2$, and two on seed two if $X_1^1>1/2$, paying zero in
the other cases. Hold the report thereafter. Conditional on the base
path the mean future payment is one, and stopping early pays zero.
This gives public $\ec$ validity although each section fails on
some deterministic $\ec$ or $\scs$ input. For $\mc$ the low price
can have probability above $1/2$ by balancing on a rare high branch,
and constant one witnesses the other failure. Hence no mixture of
sectionwise valid rules can dominate the reports on each fixed
history almost everywhere in the seed.

\begin{proposition}[Public observation]\label{prop:seed}
For a public seed and $\ec$ output, use every bounded horizon $n$
and finite Borel partition $(A_j)_{j=1}^m$ of the seed space. Augment
the base observations by $m$ adapted flags, each declaring once by
$n$, at its date $\sigma_j$. Public validity is equivalent to a
cost-at-most-one hedge of the terminal claim
\begin{equation}\label{eq:seed}
           \sum_{j=1}^m\int_{A_j}
               F(u,X_{0:\sigma_j})\,\td\mu(u)
\end{equation}
on each such marked tree, simultaneously over all its histories.
Use \pf\ for $\ec$ inputs and \sfw\ for $\scs,\mc$ inputs. At a
unit root allow separate tests for each initial flag vector. At mean
start use a common initial budget and slopes across the initial marks.

For $\scs$ or $\mc$ inputs with $\scs$ output the public test is the
initial mean test for $\bar F$ and \eqref{eq:local} for every
positive-measure cell average $\mu(A)^{-1}\int_A F\,\td\mu$.
There is no separate initial mean budget on a cell. An additional
almost sure cap or unit requirement on the initial report is imposed
on the public report itself.
\end{proposition}

\begin{proof}
Use $\sigma_j$ on $A_j$ to get necessity of the terminal expectation
test. Conversely approximate each event of a bounded product-filtration
stop by a finite union of measurable rectangles at that date in
product measure. This approximation holds because the rectangle
algebra generates the product sigma field and the class admitting
approximation in measure is a monotone class. Refine the finitely
many seed sets to a common partition. Take the first occurrence of
the approximating events with fallback $n$. The probability of a
different date is at most the sum of the event errors. Choose summable
errors along a sequence, giving eventual agreement almost surely.
Fatou proves sufficiency.

The finite experiments and Lemma~\ref{lem:select} carry these flags
as additional observations. The holdings see declarations only when
made, and the gains use prices alone. A zero continuation can always
finish the missing declarations. In the martingale replacement a
constant new branch can finish them too. At a unit start conditioning
on an initial flag atom preserves $\ec$ bounds by stopping at zero
time off the atom, and preserves the conditional mean tests for
$\scs,\mc$. At a mean start the zero-price completion works with
permitted marks. Theorems~\ref{thm:pf} and \ref{thm:sf} in this
marked setting prove the hedge characterization.

For the supermartingale assertion integrate the public conditional
inequality over any rectangle consisting of a base event at the
current date and a seed cell. This gives exactly the base conditional
test of the cell average. Inserting an arbitrary finite kernel on a
reachable atom proves necessity of \eqref{eq:local} as before.
Conversely the inequalities extend from finite disjoint unions of
rectangles to the product sigma field by a monotone class argument.
Integrability follows inductively by using the whole space, starting
with the initial mean test.
\end{proof}

\begin{proposition}[Public unit reports]\label{prop:normseed}
If $F(u,x_0)=1$ at every allowed root, public $\ec$ validity is
equivalent to domination by jointly Borel unit-cost strategies of the
corresponding type, feasible for every seed, in the following sense.
For every fixed reachable $h$, $F(u,h)\le W(u,h)$ for
$\mu$-almost every $u$.
\end{proposition}

\begin{proof}
The stated domination suffices by Fubini against any independent base
law, simultaneously at countably many dates, and sectionwise stopping.
For necessity fix a finite experiment and a reporting time. Use it on
an arbitrary seed event and report the initial one elsewhere. This
localizes the expected report for the fixed experiment to at most one
for almost every seed. For one fixed finite forest, use the finitely
many vertices of \eqref{eq:primal} or its $\scs$ version, completing
each law first. For $\mc$ use a countable sequence of replacements
of the $\scs$ vertices with $\eta\downarrow0$. Include the necessary
zero children. Outside a null set for this forest, the dual constraints
are feasible. Compact minimization makes this feasibility event Borel
in the seed, and the shrinking cell construction of
Lemma~\ref{lem:select} gives measurable choices on it. Use a default
elsewhere.

To avoid intersecting exceptional sets over all forests, use bounded
linear controls. The \pf\ variables already lie in $[0,1]$. For
\sfw\ define
\[
 B(x_0)=\max(1,\max_i x_0^i),\qquad
 B(hy)=B(h)\max\big(\{1\}\cup\{y_i/x_i:x_i>0\}\big).
\]
By affordability, next wealth is at most current wealth times the
largest live price ratio or one, whichever is larger. Thus $W(h)\le
B(h)$. Use controls $q_i(h)x_i/B(h)\in[0,1]$ at live prices and zero
elsewhere. Recovering the holdings is linear at fixed observations,
so all gains, budgets, affordability and coverage constraints are
linear in the controls.

Replace each scalar control by an element of
$\{z\in L^2(\mu):0\le z\le1\}$ with the weak topology. This order
interval is weakly closed by convexity and norm closedness. It is
compact metrizable by weak compactness of a bounded closed ball in
a separable Hilbert space and separability of the dual. Integrate
each inequality over every cell of refining finite partitions
generating the seed sigma field. These countably many tests are
equivalent to the almost sure inequalities by conditional expectation
convergence. Pairing controls with cell indicators is weakly continuous.
The coefficients are Borel in the history, and the integrals of the
reports are Borel and finite by the reachable-atom test. Every finite
subsystem is feasible by the preceding argument for a fixed forest.
Lemma~\ref{lem:select} gives Borel maps into this compact interval
of equivalence classes.

Take representatives by the limsup of the cell averages along the
partitions, giving null cells value zero. These functions are jointly
Borel and represent the selected classes almost everywhere for each
fixed history by bounded martingale convergence. Replace infeasible
initial choices by cash and top up any slack. Clamp each \pf\ outgoing
holding to the repaired incoming interval, or replace an infeasible
\sfw\ vector by zero using the recursively determined wealth. These
operations ensure feasibility everywhere. Only finitely many almost
sure inequalities and representatives affect any fixed prefix, so
the repairs preserve the claimed domination.
\end{proof}

For finitely many seeds of positive mass this gives sectionwise
validity. A single exceptional null set common to all histories
cannot be required in general. For uniform $U$ on $[0,1]$ report one
at the root and $2\,\ind_{\{X_1^1=U\}}$ thereafter. The latter payment
vanishes almost surely under every independent base law, yet every
section fails on the matching deterministic e-process path.

{\setlength{\bibsep}{3pt plus 1pt}
\bibliographystyle{plainnat}
\bibliography{references}}
\end{document}